\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=1in,vmargin=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}[section]

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={Murphy's law for isolated normal surface singularities},
  pdfauthor={Sayed Barez},pdfsubject={Ordinary deformation theory of isolated surface singularities}}
\title{Murphy's law for isolated normal surface singularities}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove Murphy's law for the completed ordinary miniversal deformation rings of isolated normal surface singularities. Over \(\mathbb C\), the completion at any complex point of the complex fiber of a scheme of finite type over \(\mathbb Z\) occurs, up to adjoining power series variables, as the ordinary miniversal ring of a normal affine cone over a smooth projective curve. The cone is generated in degree one, and the deformation problem allows inhomogeneous deformations. The construction also gives relative miniversal rings over Witt vectors of algebraically closed fields in every positive characteristic, examples with prescribed finite Witt lifting thresholds, and nonsmoothable examples. It uses a non-Cartier cut of a threefold cone. First-jet generation and vanishing of sections of a twisted dual Atiyah bundle control the two adjacent weights in the obstruction to lifting the ambient quotient diagram.
\end{abstract}

\section{Introduction}
Vakil proved Murphy's law for versal deformation spaces of isolated normal Cohen--Macaulay threefold singularities and asked the corresponding question for isolated surface singularities \cite[Theorem 1.1 M7 and \S2.7]{vakil}. The following statement concerns complete local hulls and preserves the scheme structure of the prescribed parameter germ.

\begin{theorem}[Completed Murphy's law]\label{thm:surface}
Let \(X\) be a scheme of finite type over \(\mathbb Z\), let \(x\) be a complex point of its complex fiber, and let \(A=\widehat{\mathcal O}_{X_{\mathbb C},x}\). There exist a smooth connected projective curve \(C\) over \(\mathbb C\) and a very ample line bundle \(L_C\) such that
\[
 B=\bigoplus_{j\ge0} H^0(C,L_C^{\otimes j})
\]
is normal and generated in degree one, with a unique singular point at the vertex. The ordinary miniversal deformation ring of the completed singularity at that vertex is isomorphic to \(A[[t_1,\ldots,t_N]]\) for some \(N\ge0\).
\end{theorem}

An ordinary deformation is flat over a local Artin base and comes with an identification of the closed fiber. Its grading, embedding, resolution, and choice of a vertex section are all allowed to vary or disappear. Since a normal surface is Cohen--Macaulay, Theorem~\ref{thm:surface} answers Vakil's question in the completed-local setting. The construction uses parameter germs of finite type over \(\mathbb Z\).

The proof starts with a rational threefold obtained by blowing up a framed plane incidence configuration in \(\mathbb P^3\). Interpolation at additional points produces a line bundle \(P\) generating first jets, together with a polarization \(H_0\) for which \(H^0(\mathcal D_{H_0}^{\vee}(P))=0\). These properties descend to a high smooth surface section \(S\). On its section ring, take the quotient by the module of the divisor \(C\in|mH+P-K_S|\), where \(H\) is a high multiple of the polarization on \(S\). The vanishing \(T^2(R,J)=0\) for that module \(J\) supplies a lift of the ambient quotient diagram whenever the surface singularity lifts. The freedom in the equation accounts for a smooth factor of the ordinary hull. Sections~\ref{sec:witt} and \ref{sec:nonsmooth} give the arithmetic and nonsmoothability consequences.

\section{Deformation conventions and the diagram lifting criterion}\label{sec:deform}

For marked flat deformations over Artin complex bases use small extensions with kernel killed by the maximal ideal. Deformation classes lifting a fixed deformation with specified reduction form a torsor under the tangent space tensored with the small kernel whenever lifts exist. For smooth schemes the obstruction, difference and infinitesimal automorphism groups are \(H^2,H^1,H^0\) of the tangent sheaf, as follows by lifting affine gluing maps. For an affine algebra \(R\) write
\[
                 T^i(R,M)=\operatorname{Ext}^i_R(L_{R/\mathbf C},M)
\]
for cotangent cohomology. We use the standard cotangent-complex extension theorem \cite[Section 92.16]{stacksCT} and transitivity. Here is the particular consequence used below. Given a flat deformation of a diagram \(R\twoheadrightarrow B=R/J\) and a small-extension lift of \(B\), one can lift the whole diagram provided
\begin{equation}
T^2(R,J)=0.
\label{eq:diagram}
\end{equation}
Indeed the obstruction for \(R\) in \(T^2(R,R)\) maps to zero in \(T^2(R,B)\) by naturality and the existing lift of \(B\). The map is injective by \eqref{eq:diagram}. After lifting \(R\), the obstruction to lifting the algebra map is in \(T^1(R,B)\) and can be cancelled by changing the lift by \(T^1(R,R)\), which surjects by \eqref{eq:diagram}. For a direct description, pull the lifted \(B\) extension back to the old \(R\) and compare its square-zero extension class with the pushout of the lifted \(R\) extension along the reduction map of kernels. Equality of the two classes gives the lifted map, which remains surjective by nilpotence. The preceding naturality is the same extension comparison applied to the obstruction to prescribing the base extension.

We can use affine finite-type algebras for isolated singularities and then complete at the vertex. Indeed the completion map of deformation categories is smooth and induces an isomorphism on finite-dimensional tangent spaces by \cite[Lemma 93.15.1]{stacksIsol}. The same hull thus works.

\section{A rational threefold realizing the incidence germ}\label{sec:incidence}

Use \cite[Theorem 1.3 and Section 2.1]{leevakil} for framed plane incidences. One obtains a smooth map near a configuration to the prescribed affine input. For an image point over the integers that is not closed, one may first apply the construction at a closed specialization, then use openness of the smooth map and base change to the given complex point. There are four framed points in general position, all pairwise line intersections are marked, and the required nonincidences are open. By adding general lines with their intersections and general marked points on each line, we may assume each line has at least two distinct marked points and the first two lines together with their intersection span the plane. These additions are smooth choices. No frame joins are needed. Two distinct original intersecting lines determine the plane, every other line meets them, and if the two meeting points agree one can use a third line avoiding their intersection, added generally. Require every point to be on some line by adding a freely chosen line through each previously unused point with all additional intersections marked. Thus a triangle of lines forces planarity over Artin rings: two intersecting distinct lines span a relative plane and every other line contains two distinct points in it by intersection with sides of the triangle. The triangle's third line is already in the plane by the same argument. The third line can be chosen before adding the freely chosen lines through isolated points. All these choices are possible over an infinite field.

Embed the plane in \(\mathbf P^3\). Blow up the marked points, then the strict transforms of the marked lines, now disjoint. Denote the smooth projective threefold by \(Y\). Its deformation functor has hull smoothly equivalent to \(A\), in fact a power series extension after allowing smooth coordinates from the original incidence construction. Here are details to avoid any embedded-deformation assumption.

For the blowup of a smooth variety along disjoint smooth centers of codimension at least two, the exceptional divisors lift uniquely since their normal bundles are relatively \(\mathcal O(-1)\) with zero cohomology. When the base has \(H^1(\mathcal O)=H^2(\mathcal O)=0\), one can also directly undo the blowup on any Artin deformation. Lift a sufficiently high ample line bundle pulled back from downstairs and use its section algebra. Higher cohomology vanishes in all positive powers by Serre and the blowup pushforward of the structure sheaf, and the line bundle lifts uniquely in isomorphism class by the two vanishings. Thus this gives a flat deformation downstairs by relative Proj, with a morphism by lifted sections. For each lifted exceptional divisor the restriction of the same section algebra gives the deformed center, because on the closed fiber it is pulled back from the center, and for a sufficiently high initial choice all positive powers have vanishing higher cohomology and restriction on sections is onto. This works simultaneously for their disjoint union. The ideal of the resulting center pulls back onto the invertible ideal of the lifted exceptional divisor by Nakayama. Factor through the blowup, which is flat by relative regular coordinates. The factor map is an isomorphism since it is so on the special fiber and both schemes are flat over the Artin base. This construction is compatible with markings. The necessary vanishings hold by the blow-up formula for the structure sheaf, starting with \(\mathbb P^3\).

Undo the line blowups and then the point blowups. Each lifted strict line meets each incident point exceptional divisor in one relative point by transversality, and stays disjoint from the rest. Its blowdown is a relative line since its restricted hyperplane degree is one. Conversely incidence gives those strict transforms. The plane and four-point frame remove the freedom in choosing plane coordinates. Changing the ambient plane or this frame is effected by an ambient projective transformation lifting the identity when the two choices agree on the closed fiber. The remaining stabilizer acts trivially on the plane data. This proves the hull assertion as in \cite[Proposition 3.2]{vakil}, now using lines in a threefold. Additional general points off the centers can be blown up in this construction. Choose at least five in projective general position to kill the residual infinitesimal stabilizer. After normalizing these as a projective frame the extra parameters are smooth over the framed plane data by local triviality of frame choices.

\section{First-jet generation and Atiyah-bundle vanishing}\label{sec:jet}

For a line bundle \(H\) write \(\mathcal D_H\) for its Atiyah bundle, dual to \(J^1(H)\otimes H^{-1}\), where \(J^1\) denotes first principal parts. Thus
\[
        0\longrightarrow\Omega^1\longrightarrow\mathcal D_H^\vee
                       \longrightarrow\mathcal O\longrightarrow0
\]
has extension class \(c_1(H)\) up to a fixed sign. We use additive notation for line bundles.

Let h be the plane-hyperplane class pulled back from \(\mathbf P^3\) to \(Y\). Choose an effective exceptional divisor \(E\) with \(-E\) relatively ample for the composite blowdown (weight earlier exceptional divisors sufficiently highly). Then \(L=dh-E\) is arbitrarily jet ample for any fixed finite jet order if \(E\) is chosen sufficiently divisible first and d large afterwards. For example choose \(d_0 h-E_0\) very ample, multiply by a fixed large integer to separate subschemes of bounded length, and tensor by additional globally generated hyperplane powers. For the same choices \(H^1(Y,L)=0\) by relative Serre vanishing and then ordinary Serre vanishing. Further
\[
 h^0(Y,L)=\binom{d+3}{3}-O(d)
\]
since \(E\) is fixed over a union of curves and points and its pushforward ideal has quotient of dimension at most one.

Blow up \(m=\binom{d+2}{3}\) additional general points off the exceptional locus. Write \(\pi:Y'\to Y\), with exceptional divisors \(E_i\), and
\[
                     P=\pi^*L-\sum E_i .
\]
Take \(d\) large throughout. Simple general points impose independent conditions by successive evaluation on a nonzero section. Hence \(H^1(Y',P)=0\). As above \(Y'\) has no infinitesimal automorphisms, and its deformation hull is \(A\) with smooth parameters.

\subsection{First jets}

 We show \(P\) generates all its first jets, including over the new exceptional divisors. For any fixed subset of at most 30 of the chosen points, imposing jets up to order two there and simple conditions elsewhere is independent. Indeed choose the subset first and use the fixed finite jet ampleness of \(L\), then impose the other general points. The excess dimension \(h^0(L)-m\) tends to infinity. There are finitely many such subsets. Over a blown-up point the linear and quadratic Taylor coefficients give arbitrary first jets in a blowup chart, as is clear on dividing \(f(x,xy,xz)\) by \(x\).

For \(x\) off the chosen points, failure of first-jet generation is a linear dependence in \(H^0(L)^*\) between a nonzero first-jet functional at \(x\) and the evaluations at a subset of \(r\) chosen points, all \(r\) coefficients nonzero. If \(r\le30\) this contradicts fixed finite jet ampleness, also when \(x\) lies along an old exceptional divisor. Otherwise fix the subset of \(r\) with nonzero coefficients. Trivialize evaluation lines over finitely many charts, and map the open of \(m\)-tuples satisfying our independence conditions times the torus of \(r\) nonzero coefficients to the dual of the section space by taking their weighted sum of evaluations. Everywhere the differential has rank at least \(r+12\). Variations of coefficients span the \(r\) evaluations. Variations of any four of the \(r\) points yield twelve independent derivatives modulo the span of all \(m\) evaluations, by the interpolation above. Every fiber therefore has dimension at most \(3m-12\) by the tangent bound, in any characteristic. The affine union of the spaces of first-jet functionals at arbitrary \(x\) has dimension at most \(3+4=7\). Its preimage projects to a set of dimension at most \(3m-5\), so cannot cover general tuples. There are only finitely many supports. This proves the assertion without a generic-smoothness assumption.

\subsection{Atiyah vanishing}

 First take the nonample class h on \(Y'\). Any section of \(\mathcal D_h^\vee(P)\) gives on the plane-space complement of the centers a section of \(\mathcal D_{\mathcal O(1)}^\vee(d)\), hence extends over \(\mathbf P^3\) by codimension two and reflexivity. This bundle is \(\mathcal O(d-1)^4\) since linear forms generate first jets isomorphically on projective space. The extended section must vanish at all \(m\) new points. Indeed the pullback in the Atiyah extension acts by pullback on differentials and identity on the scalar quotient. At each direction of an exceptional divisor its image vanishes there by the factor \(-E_i\). Thus the quotient component is zero and the covector annihilates every radial direction. General interpolation at \(m\) points kills all four forms of degree \(d-1\). Hence \(H^0(\mathcal D_h^\vee(P))=0\).

Equivalently \(H^0(\Omega^1_{Y'}(P))=0\) and the connecting map from \(H^0(P)\) to \(H^1(\Omega^1_{Y'}(P))\) by \(c_1(h)\) is injective. Replace h by \(H_0=kh+H_{\rm amp}\) with a fixed ample class and \(k\) large. This is ample and the connecting map is still injective by its maximal minor with nonzero leading coefficient. Consequently
\begin{equation}
H^0(Y',\mathcal D_{H_0}^\vee(P))=0.
\label{eq:atiyah-threefold}
\end{equation}

\section{A smooth surface section with the same deformation type}\label{sec:slice}

Take a general smooth divisor \(S\) in a sufficiently high multiple of \(H_0\) on \(Y'\). Then \(K_S-P\) is ample, \(H^1(S,\mathcal O)=H^1(S,P)=0\), and \(P\) on \(S\) generates first jets. The vanishings follow by restriction, duality and Serre vanishing. Moreover
\begin{equation}
H^0(S,\mathcal D_{H_0|S}^\vee(P))=0.
\label{eq:atiyah-surface}
\end{equation}
Indeed first restrict \eqref{eq:atiyah-threefold} using \(H^1(\mathcal D_{H_0}^\vee(P-S))=0\) by duality and Serre on the threefold. Then quotient by the conormal \(\mathcal O_S(P-S)\), whose first cohomology vanishes by Kodaira and duality on \(S\). The tangent sequence embeds \(T_S\) in \(T_{Y'}|_S\). The latter bundle has no global sections since \(H^0(T_{Y'})=H^1(T_{Y'}(-S))=0\).

Here every abstract deformation of \(S\) comes from its ambient divisor construction, compatibly over small extensions. In fact \(H^i(T_{Y'}(-S))=0\) for \(i=0,1,2\) by duality and Serre. Thus the map \(H^1(T_{Y'})\to H^1(T_{Y'}|_S)\) is an isomorphism and that on \(H^2\) is injective. A given lift of \(S\) makes the ambient obstruction zero after restriction, by the obstruction comparison for deforming a morphism. One may see this directly by mapping the lifted affine charts of \(S\) into arbitrary local lifts of the smooth target. Their differences on overlaps have coboundary the restricted triple-overlap defect of the target. Lift the ambient variety, change its transitions by the unique correcting \(H^1(T_{Y'})\) class, and then lift the inclusion. A lift is a relative Cartier divisor by flatness and the special fiber, and the inclusion has no independent difference class since \(H^0(T_{Y'}|_S)=0\). Conversely the divisor deforms smoothly over the ambient deformation by the structure sheaf vanishings and \(H^1(\mathcal O_{Y'}(S))=0\). Hence \(S\) has miniversal ring \(A\) with power series variables and all deformations in this miniversal family carry the restrictions of the line bundles \(P,H_0\) from the threefold. There are no infinitesimal choices of their isomorphism classes by \(H^1(S,\mathcal O)=0\). These facts also apply with \(H=N H_0|_S\) for any positive integer \(N\). The bundle in \eqref{eq:atiyah-surface} is unchanged up to isomorphism by scaling the extension class in characteristic zero.

\section{The ambient cone and the offset divisor}\label{sec:cone}

Choose \(H=NH_0|_S\) with \(N\) sufficiently large, so the section ring
\[
               R=\bigoplus_{k\ge0}H^0(S,kH)
\]
is generated in degree one and \(H^1(S,kH)=0\) for every integer \(k\). These follow from high normal generation, Serre vanishing, regularity of \(S\) and duality. Its puncture \(U\) is the \(H^{-1}\)-torsor with the zero section removed, with affine projection \(p\) to \(S\). The tangent sheaf is \(p^*\mathcal D_H\), using the vertical logarithmic derivative. Equivalently a degree-zero vector field acts on sections of \(H\) by differential operators with scalar symbol, and the degree-\(k\) vector fields are the twists by \(kH\).

The ordinary cone deformation hull is the surface hull from Section~\ref{sec:slice}. To see this, \(H^1(U,T_U)\) consists only of weight zero for large \(N\) by Serre vanishing and its dual for \(\mathcal D_H(kH)\) whenever \(k\ne0\). In weight zero the group maps isomorphically to \(H^1(S,T_S)\) since \(H^1(S,\mathcal O)=0\) and every infinitesimal deformation carries \(H\). The cone family from \(S\) is flat by lifting sections. If a small-extension lift of the cone is given, its restriction lifts \(U\). For any tentative lifts of affine transitions for the polarized surface the triple defects on the torsor are the degree-zero inclusions of the polarized defects, namely the map
\[
                  H^2(S,\mathcal D_H)\hookrightarrow H^2(U,T_U).
\]
This is split by weights. The polarized lifts thus exist, and the tangent isomorphism lets us adjust them to the given torsor lift. Taking sections recovers the entire affine deformation, since \(H^0(U,\mathcal O)=R\), \(H^1(U,\mathcal O)=0\), and induction over small extensions gives the same equality relatively. This proves formal smoothness and the tangent identification.

Choose an integer \(m\ge3\) sufficiently large and a smooth connected divisor
\[
                           C\in|mH+P-K_S|
\]
by very ampleness and Bertini. Let \(J=\bigoplus_k H^0(S,kH-C)\) with the module inclusion given by the cutting section. It has no components in negative degrees. The quotient is exactly the full section ring \(B=\bigoplus_{k\ge0}H^0(C,kH|_C)\), since
\[
 H^1(S,kH-C)=H^1(S,(k-m)H+K_S-P)=0\qquad(k\in\mathbf Z).
\]
For \(k=m\) use \(H^1(P)=0\) and duality, and otherwise the two tails by Serre and duality, increasing \(N\) first. Likewise \(H^1(S,kH+C)=0\) for all \(k\), using ampleness of \(K_S-P\) and dual Kodaira at the exceptional weight. These choices of \(N\) work uniformly in \(m\). Thus \(B\) is a normal standard graded surface ring, smooth on the puncture, singular at the vertex by large embedding dimension. The module \(J\) has depth three at the vertex by the graded local cohomology sequence (the section sum is saturated and the first sheaf cohomology vanishes in every weight).

\section{The cotangent obstruction vanishes in every weight}\label{sec:obstruction}

On \(U\) the module \(J\) restricts to \(p^*\mathcal O_S(-C)\). Since \(J\) has depth three, restriction gives an injection
\[
 T^2(R,J)\hookrightarrow H^2(U,T_U\otimes J|_U).
\]
Indeed compute by the dual of a degreewise finite free resolution of the cotangent complex against \(J\). The terms of the local cohomology complex supported at the vertex contribute only from total degree three on. Since the puncture is smooth its cotangent complex is just the differentials. The image of the displayed injection is killed by the map to
\[
                        H^0(H)^*\otimes H^2(U,J|_U)\eqref{eq:diagram}
\]
induced by differentiating the degree-one embedding coordinates (the shift here sends weight \(k\) to weight \(k+1\)). This follows by functoriality, since the analogous second Ext against the free module of ambient differentials on the affine cone is zero.

We show this latter map on the puncture is injective on \emph{every} weight. In weight \(k\) it is
\[
 H^2(S,\mathcal D_H(kH-C))\longrightarrow
 H^0(H)^*\otimes H^2(S,(k+1)H-C).
\]
Evaluating an invariant vector field on a coordinate section is exactly its first-order differential-operator evaluation. By Serre duality and \(r=k-m\), the required surjection is
\begin{equation}
H^0(H)\otimes H^0(P-(r+1)H)\longrightarrow
                   H^0(J^1(H)\otimes(P-(r+1)H)),
 \qquad s\otimes t\mapsto j^1(s)t .
\label{eq:jet}
\end{equation}
Here \(J^1(H)\) is the sheaf of jets, unrelated to the ideal \(J\). The four cases are as follows.

\begin{itemize}
\item For \(r>0\) the target is zero by sufficiently negative twist of \(\mathcal D_{H_0}^\vee(P)\). For \(r=0\) it is zero by \eqref{eq:atiyah-surface}.
\item For \(r=-1\) the second line bundle is \(P\). On the first infinitesimal neighborhood of the diagonal in \(S\times S\), interchange the two factors. It identifies the target of \eqref{eq:jet} with \(H^0(J^1(P)\otimes H)\) and identifies the map with \(s\otimes t\mapsto s j^1(t)\). The first-jet evaluation for \(P\) is a surjective sheaf map by Section~\ref{sec:jet}. Its fixed kernel, tensored with \(H\), has zero first cohomology for large \(N\). This proves \eqref{eq:jet}.
\item For \(r\le-2\) use that the first cohomology of
\end{itemize}
\[
       \mathcal I_\Delta^2\otimes (H\boxtimes(P+jH))
\]
vanishes uniformly for every \(j=-r-1\ge1\) when \(N\) is large. Here tensoring by a line bundle is written multiplicatively in the display. For a direct justification absorb the fixed \(P\) into the coherent sheaf and choose a very ample power of \(H_0\), with \(N\) a multiple of that exponent. Resolve for the first four steps on \(S\times S\) by finite sums of negative powers of the product very ample line via Serre generation. After the indicated twists all the terms used have no positive cohomology by Künneth and Serre, uniformly in \(j\). The remaining obstruction is in degree five on a fourfold. Restriction to the first neighborhood of the diagonal is exactly \eqref{eq:jet}.

Thus \(T^2(R,J)=0\). The two terms of the offset control the boundary weights. The use of K cancels the canonical term from duality. \(P\) has enough jets to handle one adjacent weight yet has no section lifting through the dual Atiyah extension at the next weight. 

\section{The full ordinary deformation hull}\label{sec:hull}

Let \(\mathcal P\) be the complete ambient hull of Section~\ref{sec:cone}. Use its polarized surface family, carrying also \(P\), and the relative offset \(mH+P-K_S\). Over the puncture the chosen equation for \(C\) is a section \(f\) of the pullback of this line bundle, in weight \(m\) after identifying that pullback with the pullback of \(P-K_S\) by the tautological trivialization of \(H\). Equivalently keep the full line bundle \(C\) on the base and call \(f\) a weight-zero section of its pullback. We use the latter convention here.

For clarity consider any Artin pullback of the ambient family and write \(\mathcal M\) for the module of all sections on its puncture of the inverse offset line bundle, that is the inverse of the pullback of \(\mathcal O_S(C)\). The vanishings in Section~\ref{sec:cone} in every weight show that this module and its dual-line section module are flat over the Artin base with reduction commuting with base change. This follows by taking direct sums of the weightwise small-extension sequences. They are finite modules over the ambient ring by finite generation on the closed fiber and nilpotence. Every lift \(f'\) of \(f\) as a section of the positive line bundle gives a map
\[
                    \mathcal M\xrightarrow{f'}\mathcal R
\]
which is injective with flat cokernel by the local flatness criterion, since the closed-fiber map is injective between base-flat modules. Its image is an ideal, yielding a deformation of the quotient. Sections lift without obstruction since \(H^1(U,p^*\mathcal O_S(C))=0\).

Conversely any flat quotient reducing to \(R\to B\) on such an Artin ambient deformation is of this form. Its kernel is flat, and on the puncture it is a line bundle by reducing locally and lifting one generator. Its identification with the prescribed inverse line bundle can be lifted compatibly with previous identifications through any small extension, since \(H^1(U,\mathcal O_U)=0\). The inclusion on the puncture is therefore given by a section. The whole kernel is recovered from that inclusion by taking sections. Indeed the kernel has depth at least two at the vertex by the small-extension filtration with graded pieces \(J\). This proves the assertion even for inhomogeneous deformations, including those for which no section through the old vertex has been specified.

We finish with the tangent and obstruction details so that no assertion about a marked diagram is substituted for a statement on surface singularities. By the depth-three injection in degree one, the map
\[
                     T^1(R,J)\longrightarrow T^1(R,R)
\]
is zero. Its image could occur only in weight zero by Section~\ref{sec:cone}, and the weight-zero source injects into \(H^1(S,\mathcal D_H(-C))=0\) by duality and Serre for \(m\) large, chosen after \(H\). Therefore \(T^1(R,R)\to T^1(R,B)\) is injective, and it is surjective by \eqref{eq:diagram}. Transitivity gives the exact sequence
\[
 \operatorname{Hom}_B(J/J^2,B)\longrightarrow T^1(B,B)
       \longrightarrow T^1(R,B)\longrightarrow 0,
\]
where surjectivity on the right follows because every ambient tangent lifts to a quotient by the section construction. More explicitly, the pullback of the \(B\) extension class to \(R\) is the pushout of its ambient extension class, and these exhaust \(T^1(R,B)\). The first arrow is the tangent map from embedded deformations in a fixed ambient. By the preceding paragraph, all these embedded deformations are obtained by section variations. Choose a finite list of variations \(f_1,\ldots,f_q\) of \(f\) whose images give a basis of the kernel of the middle arrow. Finiteness follows from smoothness of the surface puncture. Lift \(f\) and these sections to the formal family over \(\mathcal P\) by the weightwise vanishings. Over \(\mathcal P[[z_1,\ldots,z_q]]\) take the equation
\[
                              \widetilde f+\sum z_i\widetilde f_i .
\]

This family has bijective tangent map. It is formally smooth for ordinary deformations of \(B\). Indeed given a small-extension lift of its \(B\) member, \eqref{eq:diagram} first lifts the ambient quotient diagram, respecting the given reduction. The ambient member is induced by a lift of the map out of \(\mathcal P\) with its isomorphism on the preceding level, by Section~\ref{sec:cone}. On this ambient lift choose arbitrary lifts of the \(z\) coordinates. The result and the desired \(B\) member now differ by the image of an embedded first-order variation tensored with the small kernel, since their ambient members agree. This follows directly by subtracting the two lifted equations on the puncture with compatible identifications, or by the difference-class map to \(T^1(R,B)\). Correct the \(z\) coordinates by the chosen basis to remove that difference. This gives a marked isomorphism lifting the preceding one. Thus the exhibited base is a hull, proving Theorem~\ref{thm:surface}.

\section{Relative hulls over Witt vectors}\label{sec:witt}

\begin{theorem}[Relative arithmetic universality]\label{thm:witt}
Let \(k\) be an algebraically closed field of characteristic \(p>0\), let \(\Lambda=W(k)\), and let \(x\) be a \(k\)-point of a finite-type \(\mathbb Z\)-scheme \(X\). Put \(A=\widehat{\mathcal O}_{X_{\Lambda},x}\), with \(x\) viewed in the special fiber. There exists a standard graded normal affine surface cone over \(k\), smooth away from its vertex, whose ordinary deformation functor over Artin local \(\Lambda\)-algebras with residue field \(k\) has hull \(A[[t_1,\ldots,t_N]]\). Its equal-characteristic hull is obtained by reducing modulo \(p\).
\end{theorem}
\begin{proof}
The characteristic-dependent steps are as follows.

\begin{itemize}
\item The smooth arithmetic incidence realization is supplied by \cite[Section 2.1]{leevakil}, which works before reducing the equations modulo \(p\). For a point with nonclosed image one uses the same smooth-open argument as in Section~\ref{sec:incidence}, now starting at a closed specialization in characteristic \(p\). The resulting residue extension can be embedded in \(k\) on the required nonempty finite-type fiber. Frame normalizations, obstructions to lifting line bundles, blowups in smooth centers, the inverse section algebra construction and the distinct-incidence open conditions all work over Artin \(\Lambda\)-bases. More explicitly, after the plane frame has been normalized, ambient transformations acting as the identity on that plane act on its affine complement as translations and scalar dilations. Use the first extra point to fix the translation and one nonzero coordinate of the difference to the second point to fix the scale. This is a slice with free remaining parameters over the normalized plane incidence. It also proves triviality of the infinitesimal stabilizer in all characteristics.
\item The first-jet argument in Section~\ref{sec:jet} used fiber dimension bounded by tangent dimension, not generic smoothness. For the ample class in \eqref{eq:atiyah-threefold} take \(H_0=h+pH_{\rm amp}\). Its extension class on the special fiber equals that of \(h\). In Section~\ref{sec:cone} take \(N\gg0\) prime to \(p\), so \eqref{eq:atiyah-surface} still holds. For the bivariate Serre argument in Section~\ref{sec:obstruction} one may use a very ample power coprime to \(p\), and take \(N\) a sufficiently large multiple of that power also prime to \(p\). No division by the degree of the curve or vertex grading occurs. Principal parts of order one and the interchange of diagonal factors work in every characteristic.
\item All negative-twist vanishings on the threefold result from Serre vanishing and duality. Replace both uses of Kodaira on \(S\) explicitly. For the conormal step use the sequence from \(P-2S\) to \(P-S\) on \(Y'\) with quotient \(\mathcal O_S(P-S)\), and for the curve offset use \(P-K_{Y'}-2S\) to \(P-K_{Y'}-S\) with quotient \(\mathcal O_S(P-K_S)\) by adjunction. In both sequences the required outer groups are the first and second cohomology of sufficiently negative twists on the threefold. They vanish by Serre duality followed by Serre vanishing. Thus the first cohomology of both quotients is zero. All Bertini arguments use sufficiently very ample, separable complete systems over the infinite algebraically closed field.
\item All obstruction and difference spaces used above are relative small-extension groups on the special fiber. For instance the cotangent complex of the old flat algebra relative to its Artin base reduces by derived base change to the cotangent complex over \(k\). In \cite[Lemma 92.16.1]{stacksCT} the kernel coefficients are special-fiber modules, so the stated \(T^i\) comparisons are unchanged. For the punctured cone, use lifted line-bundle transitions on affine smooth charts. Triple defects lie in the small kernel and act as derivations, with degree-zero part the Atiyah bundle exactly as in characteristic zero. The splitting by weights is a Laurent sum, with no averaging over a finite group. The small-extension argument compares lifts \emph{when they exist}, so it never assumes a characteristic-zero lifting of the original configuration. \cite[Lemma 93.15.1]{stacksIsol} applies to isolated singularities and the chosen coefficient ring. Formal smoothness and the relative tangent isomorphism in Section~\ref{sec:hull} give the claimed relative hull.
\end{itemize}

\end{proof}

\begin{corollary}[Prescribed Witt lifting thickness]\label{cor:thickness}
For every positive integer \(a\), there is an isolated normal surface singularity over \(k\) that lifts flatly to \(W_a(k)\) and has no flat lift to \(W_{a+1}(k)\).
\end{corollary}
\begin{proof}
Taking \(A=\Lambda/(p^a)\) for any integer \(a\ge1\) gives a singularity lifting flatly to \(W_a(k)\) but not \(W_{a+1}(k)\). Indeed a lift induces a local map from the hull by successive small extensions. No such map can kill \(p^a\) in \(W_{a+1}(k)\), while the quotient map to \(W_a(k)\) extends over the free parameters.\end{proof}

\section{Nonsmoothability}\label{sec:nonsmooth}

\begin{proposition}[Nonsmoothability]\label{prop:nonsmooth}
The cones in Theorems~\ref{thm:surface} and \ref{thm:witt} can be chosen to admit no one-parameter smoothing over a complete discrete valuation ring with the indicated residue field and coefficient map.
\end{proposition}
\begin{proof}
Increase \(N\) in Section~\ref{sec:cone} so that 
\[
             h^0(S,H)>h^0(S,K_S-P)+2,
 \qquad H^0(S,K_S-P-H)=0 .
\]
Use the homogeneous grading of the ambient cone, allowing inhomogeneous sections as in Section~\ref{sec:hull}. The sections of the inverse cutting line start at weight \(m\), with weight-m part \(H^0(S,K_S-P)\). The positive cutting line has no sections below weight \(1-m\) since \(H^0(S,P-K_S)=0\). Both statements persist in the Artin family by the fixed-weight cohomology and base-change arguments. Consequently the products defining the ideal of every lifted equation have no constant term, and all linear terms come from the weight-m part of the inverse line multiplied by the single weight-\((1-m)\) component of the lifted equation.

By formal smoothness, a deformation over a complete discrete valuation ring can be obtained from the hull and its family, with compatible marked isomorphisms over all Artin truncations by successive lifting. Thus it has the ambient vertex section. In a presentation by power series in the \(h^0(S,H)\) ambient variables over the valuation ring, the ambient cone relations start in degree two by relative generation and choice of a basis of \(H^0(H)\). In the quotient the linear equations at the section have rank at most \(h^0(S,K_S-P)\), even over the fraction field. Indeed the weight-m source is finite free and the coefficient of weight \(1-m\) is a compatible vector. The resulting finitely generated submodule of the degree-one piece is closed for the valuation topology. Hence all minors of size \(h^0(S,H)-2\) of the matrix of relative differentials vanish at the generic section. Equivalently the relative Zariski tangent dimension there exceeds two. A flat deformation with smooth two-dimensional generic fiber is impossible. 
\end{proof}

\end{document}